\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{golden-snark-flow}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{golden-snark-flow}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\AtBeginDocument{%
  }
\declaretheorem[name=Conjecture]{conjecture}

\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}
\setcaptionfont{\normalfont\footnotesize\raggedright}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{golden-snark-flow}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{golden-snark-flow}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{golden-snark-flow}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{golden-snark-flow}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AH77\endcsname{%
  K.~Appel and W.~Haken.
  \href{https://doi.org/10.1215/ijm/1256049011}{\emph{Every planar map is four colorable. Part~I: Discharging}}.
  Illinois J. Math. \textbf{21} (1977), 429--490.}
\expandafter\def\csname paper@AHK77\endcsname{%
  K.~Appel, W.~Haken and J.~Koch.
  \href{https://doi.org/10.1215/ijm/1256049012}{\emph{Every planar map is four colorable. Part~II: Reducibility}}.
  Illinois J. Math. \textbf{21} (1977), 491--567.}
\expandafter\def\csname paper@AK16\endcsname{%
  Ian Agol and Vyacheslav Krushkal.
  \href{https://doi.org/10.1215/ijm/1498032033}{\emph{Tutte relations, TQFT, and planarity of cubic graphs}}.
  Illinois J. Math. \textbf{60} (2016), 273--288 (arXiv:1512.07339).}
\expandafter\def\csname paper@AK19\endcsname{%
  Ian Agol and Vyacheslav Krushkal.
  \href{https://doi.org/10.1090/pspum/102/01}{\emph{Structure of the flow and Yamada polynomials of cubic graphs}}.
  In \emph{Breadth in Contemporary Topology}, Proc. Sympos. Pure Math. \textbf{102}, Amer. Math. Soc., Providence, RI, 2019, 1--20 (arXiv:1801.00502).}
\expandafter\def\csname paper@Die25\endcsname{%
  Reinhard Diestel.
  \href{https://doi.org/10.1007/978-3-662-70107-2}{\emph{Graph Theory}}.
  6th ed., Graduate Texts in Mathematics \textbf{173}, Springer, Berlin, 2025.}
\expandafter\def\csname paper@Don19\endcsname{%
  Fengming Dong.
  \href{https://doi.org/10.1002/jgt.22458}{\emph{A survey on the study of real zeros of flow polynomials}}.
  J. Graph Theory \textbf{92} (2019), 361--376 (arXiv:2007.05195).}
\expandafter\def\csname paper@Jac07\endcsname{%
  Bill Jackson.
  \href{https://doi.org/10.1017/S0963548306007747}{\emph{Zero-free intervals for flow polynomials of near-cubic graphs}}.
  Combin. Probab. Comput. \textbf{16} (2007), 85--108.}
\expandafter\def\csname paper@JS13\endcsname{%
  Jesper Lykke Jacobsen and Jes\'us Salas.
  \href{https://doi.org/10.1016/j.jctb.2013.06.001}{\emph{Is the five-flow conjecture almost false?}}
  J. Combin. Theory Ser.~B \textbf{103} (2013), 532--565 (arXiv:1009.4062v4).}
\expandafter\def\csname paper@Kon16\endcsname{%
  D\'enes K\H{o}nig.
  \href{https://doi.org/10.1007/BF01456961}{\emph{\"Uber Graphen und ihre Anwendung auf Determinantentheorie und Mengenlehre}}.
  Math. Ann. \textbf{77} (1916), 453--465.}
\expandafter\def\csname paper@Kur30\endcsname{%
  Casimir Kuratowski.
  \href{https://doi.org/10.4064/fm-15-1-271-283}{\emph{Sur le probl\`eme des courbes gauches en Topologie}}.
  Fund. Math. \textbf{15} (1930), 271--283.}
\expandafter\def\csname paper@Roy16\endcsname{%
  Gordon Royle.
  \href{https://symomega.wordpress.com/wp-content/uploads/2016/09/gordon_royle1.pdf}{\emph{Tutte polynomials, flow polynomials and chromatic polynomials}}.
  Lecture slides, University of Western Australia, September 2016.}
\expandafter\def\csname paper@RSST97\endcsname{%
  Neil Robertson, Daniel Sanders, Paul Seymour and Robin Thomas.
  \href{https://doi.org/10.1006/jctb.1997.1750}{\emph{The four-colour theorem}}.
  J. Combin. Theory Ser.~B \textbf{70} (1997), 2--44.}
\expandafter\def\csname paper@Tai80\endcsname{%
  Peter Guthrie Tait.
  \href{https://doi.org/10.1017/S0370164600044229}{\emph{On the colouring of maps}}.
  Proc. Roy. Soc. Edinburgh \textbf{10} (1880), 501--503.}
\expandafter\def\csname paper@Tho78\endcsname{%
  A.~G.~Thomason.
  \href{https://doi.org/10.1016/S0167-5060(08)70511-9}{\emph{Hamiltonian cycles and uniquely edge colourable graphs}}.
  Ann. Discrete Math. \textbf{3} (1978), 259--268.}
\expandafter\def\csname paper@Tut54\endcsname{%
  William~T.~Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{\emph{A contribution to the theory of chromatic polynomials}}.
  Canad. J. Math. \textbf{6} (1954), 80--91.}
\expandafter\def\csname paper@Tut70a\endcsname{%
  William~T.~Tutte.
  \emph{More about chromatic polynomials and the golden ratio}.
  In \emph{Combinatorial Structures and their Applications} (Proc. Calgary Internat. Conf., Calgary, 1969), Gordon and Breach, New York, 1970, 439--453.}
\expandafter\def\csname paper@Tut70b\endcsname{%
  William~T.~Tutte.
  \href{https://doi.org/10.1111/j.1749-6632.1970.tb56497.x}{\emph{The golden ratio in the theory of chromatic polynomials}}.
  Ann. New York Acad. Sci. \textbf{175} (1970), 391--402.}
\expandafter\def\csname paper@Viz64\endcsname{%
  Vadim~G.~Vizing.
  \emph{On an estimate of the chromatic class of a $p$-graph} (in Russian).
  Diskret. Analiz \textbf{3} (1964), 25--30.}
\expandafter\def\csname paper@Wak94\endcsname{%
  C.~D.~Wakelin.
  \emph{Chromatic polynomials}.
  Ph.D. thesis, University of Nottingham, 1994.}

\title[Graph Puzzles V.4-preview: Lower golden inequality and flow divisibility]{Graph Puzzles V.4-preview: The lower golden inequality and sharp divisibility for cubic flow polynomials}
\author{Nikolay Ulyanov + AI-Slop}
\date{24 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.4-preview: The lower golden inequality and sharp divisibility for cubic flow polynomials},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  pdfsubject={Lower golden inequality and sharp zero-divisibility for flow polynomials of cubic multigraphs},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove two conjectures on the flow polynomial $F_G$ of a cubic
multigraph $G$. The first is the lower golden inequality of Agol and
Krushkal: if $G$ is bridgeless and has $m$ edges, then
$(-\phi)^m F_G(3-\phi)\ge F_G(2-\phi)^2$, where $\phi=(1+\sqrt5)/2$,
with equality if and only if $G$ is planar. The second is a conjecture
of Royle: $240$ divides $F_G(0)$ whenever $G$ has no proper
$3$-edge-colouring. The proof of the first combines a sign lemma of Agol
and Krushkal with a construction on two copies of $G$, each with the
same vertex removed. The resulting graph has flow polynomial value
$F_G(2-\phi)^2$ at $2-\phi$. For the second, Agol and Krushkal had
obtained the divisor $120$; we supply the remaining factor of two by a
parity argument for spanning theta subgraphs. The Petersen graph, for
which $F_G(0)=240$, shows that $240$ is best possible. Under the same
hypothesis $1680$ divides $F_G(8)$, and this divisor is also best
possible. A third conjecture, the upper golden inequality
$F_G(\phi+2)\le\phi^m F_G(\phi+1)^2$ of Agol and Krushkal for
bridgeless $G$, remains open. We show that equality holds in it if and
only if $G$ is planar: for planar $G$ this is Tutte's golden identity,
and for non-planar $G$ equality is excluded by applying the non-trivial
automorphism of $\mathbb Q(\sqrt5)$ to the first result.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

The flow polynomial $F_G(q)$ of a multigraph $G$ counts, for each
positive integer $q$, the nowhere-zero flows on $G$ with values in an
abelian group of order $q$. We prove two conjectures on the flow
polynomials of cubic graphs. The first is the lower golden inequality,
conjectured by Agol and Krushkal for bridgeless cubic graphs
(\cref{conj:lower}, proved as \cref{thm:golden}). The second is Royle's
conjecture that $240$ divides $F_G(0)$ for every cubic graph $G$ with
no proper $3$-edge-colouring (\cref{conj:royle}, proved as
\cref{thm:240}). The upper golden inequality of Agol and Krushkal
(\cref{conj:upper}) remains open; we determine when equality holds in
it (\cref{cor:conjugate-eq}). In this paper multigraphs are finite and may have loops and
parallel edges, a \emph{snark} is a connected bridgeless cubic
multigraph with no proper $3$-edge-colouring, and $\phi=(1+\sqrt5)/2$
is the golden ratio.

\Needspace{6\baselineskip}
The golden identity of Tutte~\bothcite{Tut70a} expresses the value at
$\phi+2$ of the chromatic polynomial of a planar triangulation through
the square of its value at $\phi+1$; see also Tutte's
paper~\bothcite{Tut70b} on the golden ratio. Equation~(1.1)
of~\bothcite{AK19} states the identity dually: every planar cubic graph $G$
with $m$ edges satisfies
\[
  F_G(\phi+2)=\phi^m F_G(\phi+1)^2 .
\]
Since $F_G$ has integer coefficients, the non-trivial automorphism of
$\mathbb Q(\sqrt5)$, which sends $\phi$ to $-\phi^{-1}$, turns this
identity into the equivalent one
$(-\phi)^m F_G(3-\phi)=F_G(2-\phi)^2$. Agol and Krushkal conjectured
that among bridgeless cubic graphs this conjugate identity holds for
the planar ones only, and that in general its left side is at least its
right side \citep[Conjectures~1.1 and~5.1]{AK19}.

\begin{conjecture}[Agol and Krushkal; lower golden inequality]\label{conj:lower}
Every bridgeless cubic graph $G$ with $m$ edges satisfies
\begin{equation}\label{eq:golden}
  (-\phi)^m F_G(3-\phi)\ge F_G(2-\phi)^2 ,
\end{equation}
and equality holds if and only if $G$ is planar.
\end{conjecture}

Inequality~\eqref{eq:golden} is called the golden inequality in
\citep[Section~5]{AK19}; we call it the \emph{lower golden inequality},
to distinguish it from the inequality of \cref{conj:upper} below. The
conjecture first appears in~\bothcite{AK16} as Conjecture~5.1, on the
basis of numerical evidence. The arXiv version of that paper prints the
inequality as $F_G(3-\phi)\ge(-\phi^{-1})^m F_G(2-\phi)^2$. For even
$m$ this is~\eqref{eq:golden}. For odd $m$ it is the reverse
of~\eqref{eq:golden}, and by \cref{thm:golden} it then fails for every
non-planar bridgeless $G$, for instance for $K_{3,3}$, which has nine
edges. Agol and Krushkal verified \cref{conj:lower} for an
infinite family of non-planar graphs, each of which has a drawing in
the plane with a single crossing \citep[Lemma~5.5]{AK19}. Our first
theorem proves it in general.

\begin{theorem}\label{thm:golden}
\Cref{conj:lower} is true. For every finite bridgeless cubic
multigraph $G$ with $m$ edges,
\[
  (-\phi)^m F_G(3-\phi)\ge F_G(2-\phi)^2 ,
  \tag{\ref{eq:golden}}
\]
and equality holds if and only if $G$ is planar. In particular, the
inequality is strict for every snark.
\end{theorem}

For the golden identity itself, at the arguments $\phi+1$ and $\phi+2$,
Agol and Krushkal conjecture an inequality as well
\citep[Section~5.1]{AK16}, \citep[equation~(1.4)]{AK19}.

\Needspace{7\baselineskip}
\begin{conjecture}[Agol and Krushkal; upper golden inequality]\label{conj:upper}
Every bridgeless cubic graph $G$ with $m$ edges satisfies
\[
  F_G(\phi+2)\le \phi^m F_G(\phi+1)^2 ,
\]
and equality holds if and only if $G$ is planar.
\end{conjecture}

Both sources state this conjecture for all cubic graphs. We add the
hypothesis that $G$ is bridgeless, because the flow polynomial of a
multigraph with a bridge is zero, so that a non-planar cubic graph with
a bridge satisfies the inequality with equality, contrary to the stated
characterisation of equality. Agol and Krushkal
remark that an argument analogous to their proof of
\citep[Lemma~5.5]{AK19} gives the upper golden inequality for the
graphs of that lemma. In general \cref{conj:upper} is open. The
automorphism of $\mathbb Q(\sqrt5)$ carries equality
in~\eqref{eq:golden} to equality in the upper golden inequality, so
\cref{thm:golden} determines when the latter occurs. The automorphism
does not preserve the order of the real numbers, so \cref{thm:golden} says
nothing about the inequality itself.

\begin{corollary}\label{cor:conjugate-eq}
For every finite bridgeless cubic multigraph $G$ with $m$ edges, the
equality
\[
  F_G(\phi+2)=\phi^m F_G(\phi+1)^2
\]
holds if and only if $G$ is planar. The same is true with
$|F_G(\phi+2)|$ in place of $F_G(\phi+2)$.
\end{corollary}

By \cref{cor:conjugate-eq}, \cref{conj:upper} is equivalent to the
strict inequality
\[
  F_G(\phi+2)<\phi^m F_G(\phi+1)^2
\]
for all non-planar bridgeless cubic graphs $G$.

The proof of \cref{thm:golden}, given in
\cref{sec:recurrence,sec:golden-proof}, builds on \citep{AK16}. Its
starting point is the sign lemma \citep[Lemma~3.3(1)]{AK16}, recalled
as~\eqref{eq:ak} below: for an edge $e$ joining two vertices of
degree~$3$ in a connected graph $H_1$, a combination with coefficients
$1,\phi,\phi^2$ of the values at $2-\phi$ of the flow polynomials of
$H_1$ and of two graphs obtained from $H_1$ by changes near $e$ is
zero or has the sign of $(-1)^{|V(H_1)|-|E(H_1)|}$. The sign lemma is
linear in flow polynomials, whereas~\eqref{eq:golden} contains the
square $F_G(2-\phi)^2$. Our contribution is a doubling construction
that brings the square within reach of the lemma. Removing a vertex
from a connected bridgeless cubic multigraph $G$ leaves a cubic
multigraph $P$ with three dangling edges, and two copies of $P$,
joined along corresponding dangling edges, form a cubic multigraph $B$
with $(q-1)(q-2)F_B(q)=F_G(q)^2$ (\cref{lem:d3}). Since
$(q-1)(q-2)=1$ at $q=2-\phi$, the right side of~\eqref{eq:golden} is
the single value $F_B(2-\phi)$. The same doubling applies to any number
of dangling edges. It yields a quantity $D(P)$ that equals the
difference of the two sides of~\eqref{eq:golden} when $P$ has three
dangling edges, and the sign lemma for the doubled graphs, combined
with deletion and contraction at $q=3-\phi$, gives a recurrence for
$D$ with non-negative terms (\cref{lem:recurrence}). Induction on the
number of vertices then proves~\eqref{eq:golden}, and equality for
planar $G$ is the golden identity. Equality is excluded for non-planar
$G$ by a minimal counterexample, which the recurrence reduces to
$K_{3,3}$.

The treatment of the equality case takes up two further ideas
of~\citep{AK16}. Agol and Krushkal derive from the sign lemma a
planarity criterion for $3$-connected cubic graphs, in which
non-planarity enters through a subdivision of $K_{3,3}$
\citep[Theorem~3.2 and Lemma~3.3(2)]{AK16}. For planar graphs the
combination in the sign lemma vanishes for a suitable choice of the
second graph \citep[Lemma~3.1]{AK16}, and for $3$-connected planar
cubic $G$ they bound $|F_G(2-\phi)|$ from below by removing one edge at
a time, each removal contributing a factor $\phi^2$
\citep[proof of Theorem~4.2]{AK16}.

\Needspace{5\baselineskip}
Our second result concerns the integers $F_G(0)$ and $F_G(8)$ when $G$
is a cubic multigraph with no proper $3$-edge-colouring. The flow
polynomial of such a graph is divisible by $(q-1)(q-2)(q-3)(q-4)$
(\cref{lem:small}), so $24\mid F_G(0)$. Royle made the following
conjecture on slide~30 of his lecture~\bothcite{Roy16} of 2016.

\begin{conjecture}[Royle]\label{conj:royle}
Every cubic graph $G$ with no proper $3$-edge-colouring satisfies
\[
  240\mid F_G(0).
\]
\end{conjecture}

Using the Yamada polynomial, Agol and Krushkal
\citep[Theorem~1.2]{AK19} proved that $5\mid F_G(0)$, and therefore
$120\mid F_G(0)$, for bridgeless cubic graphs of chromatic index four.
We supply the remaining factor of two, which proves \cref{conj:royle}.

\begin{theorem}\label{thm:240}
\Cref{conj:royle} is true. Every finite cubic multigraph $G$ with no
proper $3$-edge-colouring satisfies
\[
  240\mid F_G(0).
\]
The divisor $240$ is best possible.
\end{theorem}

The new factor of two comes from the value at $q=8$. Since
$(q-2)(q-4)$ divides $F_G(q)$, the integers $F_G(0)/8$ and $F_G(8)/24$
have the same parity, so $16\mid F_G(0)$ follows from $16\mid F_G(8)$,
which we prove for simple snarks in \cref{sec:divisibility}. Splitting
off one coordinate of a nowhere-zero $\mathbb F_2^3$-flow expresses
$F_G(8)$ as a sum, over certain matchings $M$ of $G$, of the numbers
$F_{G-M}(4)$ multiplied by powers of two (\cref{lem:projection}).
Modulo~$16$ only those terms remain in which $G-M$ is a spanning theta
subgraph, formed by three internally disjoint paths between two
vertices, and each of them is congruent to~$8$. A parity argument shows
that a simple non-Hamiltonian cubic graph has an even number of
spanning theta subgraphs (\cref{lem:theta}). The resulting congruence
$F_G(8)\equiv0\pmod{16}$ (\cref{lem:mod16}) has a further consequence
for nowhere-zero $\mathbb F_2^3$-flows.

\begin{corollary}\label{cor:336}
Every finite cubic multigraph $G$ with no proper $3$-edge-colouring
satisfies $1680\mid F_G(8)$. Equivalently, the number of
$3$-dimensional subspaces of the binary cycle space of $G$ whose
elements together cover $E(G)$ is a multiple of $10$. The divisor
$1680$ is best possible.
\end{corollary}

\section{A recurrence for cubic multipoles}\label{sec:recurrence}

A loop contributes two to the degree of its
vertex, and a \emph{cycle} is a connected $2$-regular multigraph. To
\emph{suppress} a vertex of degree~$2$ that carries no loop is to
delete it and to join the other ends of its two edges by a new edge,
which is a loop if the two edges were parallel.

The flow polynomial $F_G$ of a multigraph $G$ lies in $\mathbb Z[q]$,
and $F_G(q)$ is the number of nowhere-zero $\Gamma$-flows on $G$ for
every abelian group $\Gamma$ of order $q$. We use three of its
properties, which Tutte~\bothcite{Tut54} records in Section~2 of his
paper for cyclic groups, with arguments that apply to every finite
abelian group. The polynomial $F_G$ is identically zero if $G$ has a
bridge, it is the product of the flow polynomials of the components of
$G$, and
\begin{equation}\label{eq:dc}
  F_G=F_{G/f}-F_{G-f}
\end{equation}
for every edge $f$ of $G$ that is neither a loop nor a bridge. Two
further rules follow by counting flows. Suppressing a vertex of
degree~$2$ does not change the flow polynomial, because the two edges
carry the same value when one is directed into the vertex and the other
out of it. If a vertex $w$ of degree~$3$
is joined to another vertex $z$ by two parallel edges, and $G'$ is
obtained from $G$ by deleting $w$ and joining $z$ to the other end of
the third edge at $w$, then
\begin{equation}\label{eq:digon}
  F_G(q)=(q-2)F_{G'}(q),
\end{equation}
because a non-zero element of $\Gamma$ is the sum of two non-zero
elements in $q-2$ ways. In a cubic multigraph the third edge at a
vertex with a loop is a bridge, so bridgeless cubic multigraphs are
loopless.

We also use a product formula for small edge cuts. It is due to
Jackson~\bothcite[-2.2cm]{Jac07} and we quote it from the survey of
Dong~\bothcite{Don19} on real zeros of flow polynomials, where it is
Lemma~2.3. Let $G$ be a
connected bridgeless multigraph, and let $S$ be the set of edges
between a set $V_1$ of vertices and its complement $V_2$, both
non-empty. For $i=1,2$ let $G_i$ be obtained from $G$ by contracting
all edges with both ends in $V_{3-i}$. Then
\begin{equation}\label{eq:cut}
  F_{G_1}(q)F_{G_2}(q)=
  \begin{cases}
    (q-1)F_G(q) & \text{if } |S|=2,\\
    (q-1)(q-2)F_G(q) & \text{if } |S|=3.
  \end{cases}
\end{equation}

Throughout this section and the next we write
\[
  t=\phi-1=\phi^{-1},\qquad
  a=2-\phi=\phi^{-2},\qquad
  b=2-t=3-\phi,
\]
so that \cref{thm:golden} compares $F_G(b)$ with $F_G(a)^2$. We have
$0<a<1$, $a-1=-t$, $a-2=-\phi$, $b-1=t^2=(a-1)^2$ and $b-2=-t$, and
therefore $(a-1)(a-2)=1$ and $(b-1)(b-2)=-t^3$.

A \emph{multipole} consists of a multigraph, whose edges we call
\emph{internal}, together with finitely many labelled \emph{dangling
edges}. A dangling edge has one end at a vertex of the multigraph, and
its other end is free. A multipole with $d$ dangling edges is a
\emph{$d$-pole}. The degree of a vertex of a multipole counts the
internal and the dangling edges at that vertex, a loop being counted
twice. A multipole is \emph{cubic} if all its vertices have degree~$3$,
and \emph{connected} if its multigraph is connected. To \emph{join} two
dangling edges is to identify their free ends, so that the two become
a single edge between the vertices at which they were attached. To
\emph{remove} a set $U$ of vertices from a cubic multigraph or
multipole is to delete $U$, together with the dangling edges at its
vertices, and to turn every other edge with exactly one end in $U$
into a dangling edge at its other end.

Let $P$ be a connected cubic $d$-pole with $h$ vertices, where
$d\ge1$. Counting degrees shows that $h\equiv d\pmod2$ and that $P$
has $(3h+d)/2$ internal and dangling edges altogether. We associate two
multigraphs with $P$. The first, $A(P)$, is obtained by adding a new
vertex, the \emph{hub}, and attaching the free ends of all $d$ dangling
edges to it; thus $|E(A(P))|=(3h+d)/2$. The second, $B(P)$, is
obtained from two disjoint copies of $P$ by joining each dangling edge
of one copy with the corresponding dangling edge of the other; it has
$2h$ vertices and $3h$ edges.

\begin{lemma}\label{lem:bridges}
Let $P$ be a connected cubic $d$-pole with $d\ge1$. Then $A(P)$ and
$B(P)$ are connected, and $B(P)$ has a bridge if and only if $A(P)$
has one.
\end{lemma}

\begin{proof}
Both multigraphs are connected because $P$ is. For $d=1$ the edge at
the hub and the edge joining the two copies of $P$ are bridges. Let
$d\ge2$. Any two edges at the hub lie on a common cycle of $A(P)$,
because $P$ is connected. A bridge $f$ of $A(P)$ is therefore an
internal edge of $P$, the component of $A(P)-f$ that avoids the hub
contains no vertex with a dangling edge, and each copy of $f$ is a
bridge of $B(P)$. Conversely, suppose that every edge of $A(P)$ lies on
a cycle. A cycle that avoids the hub lies in each copy of $P$. A cycle
through the hub consists of two dangling edges and a path of $P$, and
the two copies of this path form a cycle of $B(P)$ with the two joined
edges. Hence every edge of $B(P)$ lies on a cycle.
\end{proof}

With the same notation, define
\begin{align*}
  L(P)&=(-1)^{(h+d)/2-1}\phi^{(3h+d)/2}F_{A(P)}(b),\\
  W(P)&=(-1)^{d-1}F_{B(P)}(a),\qquad
  D(P)=L(P)-W(P).
\end{align*}
For $d=3$ the multigraph $A(P)$ is cubic, and $D(P)$ is the left
side of~\eqref{eq:golden} minus the right side for $G=A(P)$, as the
next lemma shows.

\begin{lemma}\label{lem:d3}
For every connected cubic $3$-pole $P$,
\begin{equation}\label{eq:d3-poly}
  (q-1)(q-2)F_{B(P)}(q)=F_{A(P)}(q)^2
\end{equation}
in $\mathbb Z[q]$, and consequently
\begin{equation}\label{eq:d3-gap}
  D(P)=(-\phi)^{|E(A(P))|}F_{A(P)}(b)-F_{A(P)}(a)^2.
\end{equation}
\end{lemma}

\begin{proof}
If $A(P)$ has a bridge, then so has $B(P)$ by \cref{lem:bridges}, and
both sides of~\eqref{eq:d3-poly} vanish. Otherwise $B(P)$ is connected
and bridgeless, and the three edges that join the two copies of $P$ are the edges
between the vertex sets of the copies. Contracting the internal edges
of either copy turns $B(P)$ into $A(P)$, so~\eqref{eq:d3-poly} is the
case $|S|=3$ of~\eqref{eq:cut}.

At $q=a$ the factor $(a-1)(a-2)$ equals $1$, so
$W(P)=F_{B(P)}(a)=F_{A(P)}(a)^2$. Moreover $|E(A(P))|=3(h+1)/2$ has the
same parity as $(h+1)/2=(h+3)/2-1$, so
$L(P)=(-\phi)^{|E(A(P))|}F_{A(P)}(b)$, and~\eqref{eq:d3-gap} follows.
\end{proof}

The recurrence for $D$ consists of two relations. The first describes
the effect of attaching a new vertex to one dangling edge, the second
that of attaching a new vertex to two. The second relation rests on the
sign lemma of Agol and Krushkal, which we recall in the form we need.
Let $H_1$ be a connected multigraph in which an edge $e$ joins two distinct vertices $w,w'$ of
degree~$3$ that carry no loops and have no other common edge. Let
$wx_1,wx_2$ and $w'y_1,w'y_2$ be the remaining edges at $w$ and $w'$.
Let $H_3$ be obtained from $H_1$ by deleting $e$ and suppressing $w$
and $w'$, and let $H_2$ be obtained from $H_1-\{w,w'\}$ by adding the
edges $x_1y_1$ and $x_2y_2$. These are the graphs of
\citep[Figure~6]{AK16}; the two ways of naming the edges at $w'$
correspond to the two ribbon structures near $e$ considered there. By
\citep[Lemma~3.3(1)]{AK16}, which does not assume $H_1$ to be cubic,
\begin{equation}\label{eq:ak}
  (-1)^{|V(H_1)|-|E(H_1)|}
  \bigl(F_{H_1}(a)+\phi F_{H_2}(a)+\phi^2F_{H_3}(a)\bigr)\ge0 .
\end{equation}
The statement of the lemma in \citep{AK16} does not mention
connectedness, but it is needed: a
further component $K$ multiplies the sum by $F_K(a)$, whose sign can
differ from $(-1)^{|V(K)|-|E(K)|}$.

\begin{lemma}\label{lem:recurrence}
Let $P$ be a connected cubic $d$-pole with $h$ vertices, where $d\ge1$.
\begin{enumerate}
\item Let $P'$ be the $(d+1)$-pole obtained from $P$ by attaching one
dangling edge of $P$ to a new vertex that carries two new dangling
edges. Then
\begin{equation}\label{eq:split}
  D(P')=\phi D(P).
\end{equation}
\item Suppose that $d\ge3$, and let $i,j$ be distinct dangling edges of
$P$. Let $Y$ be the $(d-1)$-pole obtained by attaching both $i$ and $j$
to a new vertex that carries one new dangling edge, and let $Z$ be the
$(d-2)$-pole obtained by joining $i$ and $j$. Then the number
\[
  T=(-1)^{h+1}\bigl(F_{B(Y)}(a)+\phi F_{B(P)}(a)+\phi^2F_{B(Z)}(a)\bigr)
\]
is non-negative, and
\begin{equation}\label{eq:merge}
  D(Y)=\phi D(P)+\phi^2 D(Z)+T.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $w$ be the new vertex. In $A(P')$ two parallel edges join $w$
to the hub, and~\eqref{eq:digon}, applied to $w$, gives
$F_{A(P')}(q)=(q-2)F_{A(P)}(q)$. In $B(P')$ two parallel edges join the
two copies of $w$. Applying~\eqref{eq:digon} to one copy and
suppressing the other, which then has degree~$2$, gives
$F_{B(P')}(q)=(q-2)F_{B(P)}(q)$. Passing from $P$ to $P'$ increases
both $h$ and $d$ by $1$, which reverses the signs in $L$ and in $W$ and
raises the exponent of $\phi$ in $L$ by $2$. Since $b-2=-\phi^{-1}$ and
$a-2=-\phi$, we obtain
\begin{align*}
  L(P') &= (-1)\phi^2(-\phi^{-1})L(P) = \phi L(P), \\
  W(P') &= (-1)(-\phi)W(P) = \phi W(P),
\end{align*}
which proves~\eqref{eq:split}.

(ii) The multipoles $Y$ and $Z$ are connected and cubic, with $h+1$ and
$h$ vertices. We treat $L$ first. Let $w$ be the new vertex of $Y$ and
$g$ the edge of $A(Y)$ joining $w$ to the hub. It is neither a loop nor
a bridge, since $d-1\ge2$ and any two edges at the hub lie on a common
cycle of $A(Y)$. Contracting $g$ gives $A(P)$, and deleting $g$ and
suppressing $w$ gives $A(Z)$. Hence $F_{A(Y)}=F_{A(P)}-F_{A(Z)}$
by~\eqref{eq:dc}. The multigraphs $A(P)$ and $A(Z)$ have one and
two edges fewer than $A(Y)$, and the exponent $(h+d)/2-1$ of the
sign in $L$ is the same for $Y$ and $P$ and smaller by one for $Z$.
Therefore
\[
  L(Y)=\phi L(P)+\phi^2 L(Z).
\]

We turn to $W$. In $B(Y)$ an edge $g'$ joins $w$ to its copy $w'$. The
other edges at $w$ are $i$ and $j$, and those at $w'$ are their copies
$i'$ and $j'$. Deleting $g'$ and suppressing $w$ and $w'$ joins $i$
with $j$ and $i'$ with $j'$, which gives $B(Z)$. Deleting $w$ and $w'$
and joining $i$ with $i'$ and $j$ with $j'$ gives $B(P)$.
The multigraph $B(Y)$ is connected by \cref{lem:bridges},
so~\eqref{eq:ak} applies with $H_1=B(Y)$, $H_2=B(P)$ and $H_3=B(Z)$.
As $B(Y)$ has $2h+2$ vertices and $3h+3$ edges, it states that
$T\ge0$. Because $h\equiv d\pmod2$, the signs $(-1)^{d-1}$ in $W(P)$
and $(-1)^{d-3}$ in $W(Z)$ equal $(-1)^{h+1}$, and the sign
$(-1)^{d-2}$ in $W(Y)$ equals $(-1)^h$. Hence
\[
  T=-W(Y)+\phi W(P)+\phi^2 W(Z),
\]
and consequently
\[
 D(Y)=L(Y)-W(Y)=\phi D(P)+\phi^2 D(Z)+T,
\]
which is~\eqref{eq:merge}.
\end{proof}

\section{The lower golden inequality and its equality case}\label{sec:golden-proof}

We first show that $D$ is non-negative, and then deduce
\cref{thm:golden} and \cref{cor:conjugate-eq}.

\begin{proposition}\label{prop:fragment-nonneg}
Every connected cubic $d$-pole $P$ with $d\ge1$ satisfies $D(P)\ge0$.
\end{proposition}

\begin{proof}
We use induction on the number $h$ of vertices of $P$. If $A(P)$ has a
bridge, then so has $B(P)$ by \cref{lem:bridges}, whence
$L(P)=W(P)=0$ and $D(P)=0$.

From now on let $A(P)$ be bridgeless. Then $d\ge2$, since a single
edge at the hub would be a bridge, and $P$ has no loop, since the third
edge at a vertex with a loop would be a bridge as well. If $h=1$, it
follows that $d=3$, and both $A(P)$ and $B(P)$ are the
multigraph $\Theta_3$ formed by two vertices and three parallel edges.
Its nowhere-zero flows are the triples of non-zero elements with sum
zero, so its flow polynomial is $(q-1)(q-2)$. Thus
$L(P)=-\phi^3(b-1)(b-2)=-\phi^3(-t^3)=1$ and $W(P)=(a-1)(a-2)=1$, giving
$D(P)=0$.

Let $h\ge2$. No vertex of degree $3$ is a cut vertex of the bridgeless
multigraph $A(P)$, because one of the components left by deleting such
a vertex would be attached to it by a single edge. Let
$P_{\mathrm{int}}$ be the multigraph formed by the vertices and the
internal edges of $P$. We claim that some vertex $v$ of $P$ carries a
dangling edge and leaves $P_{\mathrm{int}}$ connected when it is
deleted. If $P_{\mathrm{int}}$ has no cut vertex, every vertex with a
dangling edge has this property. Otherwise let $K$ be a leaf block of
$P_{\mathrm{int}}$, where a bridge with its two ends counts as a
block, and let $c$ be the cut vertex of $P_{\mathrm{int}}$ in $K$.
Some vertex $v$ of $K-c$ carries a dangling edge, for otherwise $c$
would separate $K-c$ from the hub in $A(P)$. This $v$ is not a cut
vertex of $P_{\mathrm{int}}$, which proves the claim.

Since $P$ is connected and $h\ge2$, the vertex $v$ carries one or two
dangling edges. Let $P_0$ be the multipole obtained from $P$ by
removing $v$. It is connected and cubic, and it has $h-1$ vertices. If
$v$ carries two dangling edges, then $P_0$ is a $(d-1)$-pole and $P$ is
obtained from it as in \cref{lem:recurrence}(i), so
$D(P)=\phi D(P_0)\ge0$ by~\eqref{eq:split} and induction. If $v$
carries one dangling edge, then $P_0$ is a $(d+1)$-pole with two new
dangling edges $i,j$, and $P$ is the multipole $Y$ of
\cref{lem:recurrence}(ii) formed from $P_0$ and $i,j$. The
corresponding multipole $Z$ is a connected cubic $(d-1)$-pole with
$h-1$ vertices, so~\eqref{eq:merge}, in which $T\ge0$, and induction
give
\[
  D(P)=\phi D(P_0)+\phi^2 D(Z)+T\ge0. \qedhere
\]
\end{proof}

The proof of \cref{thm:golden} uses~\eqref{eq:cut} for $2$-edge cuts
in the following form.

\begin{lemma}\label{lem:sign-and-cut}
Let $G$ be a connected bridgeless cubic multigraph with a $2$-edge cut
$\{e_1,e_2\}$. Then $G-\{e_1,e_2\}$ has exactly two components, each of
$e_1,e_2$ has one end in each component, and the two ends in the same
component are distinct. Adding to each component a new edge between
these two ends gives connected bridgeless cubic multigraphs $G_1,G_2$
with $|E(G)|=|E(G_1)|+|E(G_2)|$ and
\begin{equation}\label{eq:two-cut}
  (q-1)F_G(q)=F_{G_1}(q)F_{G_2}(q).
\end{equation}
\end{lemma}

\begin{proof}
The multigraph $G-e_1$ is connected and has $e_2$ as a bridge, so
$G-\{e_1,e_2\}$ has exactly two components $K_1,K_2$. Each of
$e_1,e_2$ joins $K_1$ to $K_2$, since otherwise the other would be a
bridge of $G$. If $e_1$ and $e_2$ had a common end, the third edge at
that vertex would be a bridge of $G$. Hence $G_1$ and $G_2$ are
connected cubic multigraphs with $|E(G_1)|+|E(G_2)|=|E(G)|$. Every edge
of $G$ lies on a cycle. A cycle of $G$ that meets the cut contains both
$e_1$ and $e_2$, and its path in $K_i$ forms a cycle of $G_i$ with the
new edge, while a cycle that avoids the cut lies in $K_1$ or in $K_2$.
So every edge of $G_i$ lies on a cycle, and $G_1,G_2$ are bridgeless.
Contracting the edges of $K_{3-i}$ in $G$ and suppressing the resulting
vertex of degree~$2$ gives $G_i$, so~\eqref{eq:two-cut} is the case
$|S|=2$ of~\eqref{eq:cut}.
\end{proof}

\begin{proof}[Proof of \cref{thm:golden}]
For a bridgeless cubic multigraph $G$ we write
\[
  \Delta(G)=(-\phi)^{|E(G)|}F_G(b)-F_G(a)^2,\qquad
  Q(G)=\frac{(-\phi)^{|E(G)|}F_G(b)}{F_G(a)^2}.
\]
By a theorem of Wakelin~\bothcite{Wak94} that is stated as
\citep[Theorem~4.1(i)]{Don19}, the flow polynomial of a connected
bridgeless multigraph has no zero in the interval $(-\infty,1)$. As
$0<a<1$ and $F_G$ is the product of the flow polynomials of the
components of $G$, we have $F_G(a)\ne0$. So $Q(G)$ is defined, and
$\Delta(G)\ge0$ is equivalent to $Q(G)\ge1$, with equality in both or in
neither.

Let $G$ be connected. Being bridgeless and cubic, it has no loop and no
cut vertex. Hence, for any vertex $u$, removing $u$ from $G$ gives a
connected cubic $3$-pole $P$ with $A(P)=G$. By \cref{lem:d3} and
\cref{prop:fragment-nonneg}, $\Delta(G)=D(P)\ge0$. For disconnected
$G$, the numerator and the denominator of $Q(G)$ are products over the
components of $G$. Hence $Q(G)\ge1$ for every bridgeless cubic
multigraph $G$, and $Q(G)=1$ if and only if $Q(K)=1$ for every
component $K$ of $G$. This proves~\eqref{eq:golden}.

If $G$ is planar, then $Q(G)=1$. To prove this we may assume that $G$ is
connected. For simple $G$ the claim is the golden identity in its
conjugate form, equation~(7.1) of \citep{AK19}. If $G$ has parallel
edges and $G\ne\Theta_3$, then~\eqref{eq:digon} and the suppression of a
vertex give $F_G(q)=(q-2)F_{G'}(q)$ for a connected planar cubic
multigraph $G'$ with three edges fewer. It is bridgeless because
$F_G\ne0$, and $Q(G)=Q(G')$ because $(-\phi)^3(b-2)=\phi^2=(a-2)^2$. As
$Q(\Theta_3)=1$, repeating this step proves the claim.

It remains to show that $\Delta(G)>0$ for non-planar $G$. Suppose that
$\Delta(G)=0$ for some non-planar bridgeless cubic multigraph, and let
$G$ be one of minimum order. Every component $K$ of $G$ has
$Q(K)=1$ and one of them is non-planar, so $G$ is connected by
minimality.

We show that $G$ is $3$-edge-connected. Suppose that $G$ has a $2$-edge
cut, and let $G_1,G_2$ be as in \cref{lem:sign-and-cut}. Since
$|E(G)|=|E(G_1)|+|E(G_2)|$ and $b-1=(a-1)^2$,
equation~\eqref{eq:two-cut} gives $Q(G)=Q(G_1)Q(G_2)$, whence
$Q(G_1)=Q(G_2)=1$. Both $G_1$ and $G_2$ have fewer vertices than $G$,
so they are planar by minimality. Embed each of them in the plane with
its new edge on the outer face, reflecting one of the embeddings if
necessary. Deleting the two new edges and restoring $e_1$ and $e_2$
then gives a plane embedding of $G$, a contradiction. Thus $G$ is
$3$-edge-connected, and so it is simple. Indeed, $G$ is loopless, three
parallel edges would make $G$ the planar graph $\Theta_3$, and if
exactly two parallel edges joined two vertices, the two remaining edges
at these vertices would form a $2$-edge cut.

Now let $uv$ be any edge of $G$. Deleting $uv$ and suppressing $u$ and
$v$ produces a cubic multigraph $H$ with $|V(H)|=|V(G)|-2$ and
$|E(H)|=|E(G)|-3$. It is connected and bridgeless, because $G-uv$ is
$2$-edge-connected. We claim that
\begin{equation}\label{eq:descent}
  \Delta(G)\ge \phi^3\Delta(H).
\end{equation}
Let $P$ be the $4$-pole obtained from $G$ by removing $u$ and $v$. It
is connected, since each component of $G-\{u,v\}$ sends at least three
edges to $\{u,v\}$ and only four edges of $G$ leave $\{u,v\}$. Apply
\cref{lem:recurrence}(ii) to $P$ and the two dangling edges $i,j$ that
come from the edges at $v$. The $3$-pole $Y$ is obtained from $G$ by
removing $u$, so $D(Y)=\Delta(G)$ by \cref{lem:d3}. The $2$-pole $Z$
has $|V(H)|$ vertices, and suppressing the hub of $A(Z)$ gives $H$. So
$F_{A(Z)}=F_H$ and $|E(A(Z))|=|E(H)|+1$. Since $H$ is bridgeless, so
is $A(Z)$, and by \cref{lem:bridges} the multigraph $B(Z)$ is connected
and bridgeless. The two edges that join
the two copies of $Z$ are the edges between the vertex sets of the
copies, and contracting the internal edges of either copy turns $B(Z)$
into $A(Z)$. So the case $|S|=2$ of~\eqref{eq:cut} gives
$(q-1)F_{B(Z)}(q)=F_{A(Z)}(q)^2=F_H(q)^2$. Write $|V(H)|=2k$, so that
$|E(H)|=3k$. The sign in $L(Z)$ has exponent
$(2k+2)/2-1=k\equiv3k\pmod2$, the sign in $W(Z)$ is $-1$, and
$-1/(a-1)=1/t=\phi$. Therefore
\[
  L(Z)=\phi(-\phi)^{|E(H)|}F_H(b),\qquad
  W(Z)=\phi F_H(a)^2,\qquad
  D(Z)=\phi\Delta(H).
\]
Since $D(P)\ge0$ by \cref{prop:fragment-nonneg} and $T\ge0$,
equation~\eqref{eq:merge} yields
$\Delta(G)=D(Y)\ge\phi^2D(Z)=\phi^3\Delta(H)$, which
is~\eqref{eq:descent}.

We now choose the edge $uv$. Kuratowski's theorem~\bothcite{Kur30}
provides in $G$ a subdivision of $K_5$ or of $K_{3,3}$, and a
subdivision of $K_5$ has vertices of degree $4$. So $G$ contains a
subdivision $S$ of $K_{3,3}$. Suppose that $G\ne K_{3,3}$. Then some
edge $uv$ of $G$ lies outside $S$, for if $E(S)=E(G)$ then every vertex
of the connected cubic graph $G$ has degree $3$ in $S$ and
$G=S=K_{3,3}$. Neither $u$ nor $v$ is a branch vertex of $S$, since all
three edges at a branch vertex lie in $S$. If $u$ or $v$ lies on $S$,
it is an internal vertex of one of the nine paths of $S$ between branch
vertices, and suppressing it replaces two consecutive edges of that
path by one. Each of the nine paths remains a path between the same two
distinct branch vertices, so $H$ contains a subdivision of
$K_{3,3}$. Thus $H$ is non-planar and has fewer vertices than $G$, so
$\Delta(H)>0$ by the minimality of $G$, and~\eqref{eq:descent} gives
$\Delta(G)>0$, a contradiction.

Hence $G=K_{3,3}$, and we compute $\Delta(K_{3,3})$. Direct the nine
edges from one colour class to the other. For an abelian group of order
$q>2$, a nowhere-zero flow is then a $3\times3$ array of non-zero
elements in which every row and every column sums to zero. There are
$(q-1)(q-2)$ choices for the first row $(r_1,r_2,r_3)$. The second row
$(s_1,s_2,s_3)$ is another such triple, and the third row, which the
first two determine, is nowhere zero exactly when $s_j\ne-r_j$ for
$j=1,2,3$. By inclusion--exclusion, the number of choices for the
second row is
\[
  (q-1)(q-2)-3(q-2)+3-1=q^2-6q+10.
\]
Thus $F_{K_{3,3}}(q)=(q-1)(q-2)(q^2-6q+10)$. Using $a=2-\phi$,
$b=3-\phi$ and $\phi^2=\phi+1$, we compute
$F_{K_{3,3}}(a)=1\cdot(3+3\phi)=3\phi^2$ and
$F_{K_{3,3}}(b)=-\phi^{-3}(2+\phi)$, whence
\[
  \Delta(K_{3,3})
  =\phi^6(2+\phi)-9\phi^4
  =(29\phi+18)-(27\phi+18)
  =2\phi>0.
\]
This contradiction shows that equality in~\eqref{eq:golden} holds only
for planar $G$.

Finally, by an observation of Tait~\bothcite{Tai80} and the four-colour
theorem, which is proved in~\bothcite{AH77} and~\bothcite{AHK77} and
again in~\bothcite{RSST97} by a simpler argument, every planar bridgeless
cubic multigraph has a proper $3$-edge-colouring. Snarks are therefore
non-planar, and~\eqref{eq:golden} is strict for them.
\end{proof}

\begin{proof}[Proof of \cref{cor:conjugate-eq}]
The non-trivial automorphism of $\mathbb Q(\sqrt5)$ maps $\phi$ to
$-\phi^{-1}$, hence $3-\phi$ to $\phi+2$ and $2-\phi$ to $\phi+1$.
Since $F_G\in\mathbb Z[q]$, it follows that the equality
$F_G(\phi+2)=\phi^m F_G(\phi+1)^2$ holds if and only if
$(-\phi)^m F_G(3-\phi)=F_G(2-\phi)^2$, and by \cref{thm:golden} the
latter holds if and only if $G$ is planar.

Suppose now that $|F_G(\phi+2)|=\phi^m F_G(\phi+1)^2$. The disjoint
union of two copies of $G$ has $2m$ edges and flow polynomial $F_G^2$,
so it satisfies the equality without the absolute value. Hence it is
planar, and so is $G$. Conversely, if $G$ is planar, then
$F_G(\phi+2)=\phi^m F_G(\phi+1)^2\ge0$, and the absolute value changes
nothing.
\end{proof}

\section{\texorpdfstring{Divisibility of $F_G(0)$ and $F_G(8)$}{Divisibility of the values at 0 and 8}}\label{sec:divisibility}

The proofs of \cref{thm:240} and \cref{cor:336} start from the values of
$F_G$ at $q=1,2,3,4$.

\begin{lemma}\label{lem:small}
If $G$ is a cubic multigraph with no proper $3$-edge-colouring, then
$F_G(q)$ is divisible in $\mathbb Z[q]$ by
\mbox{$(q-1)(q-2)(q-3)(q-4)$}.
\end{lemma}

\begin{proof}
It suffices to show that $F_G$ vanishes at $q=1,2,3,4$, and we may
assume that $G$ is bridgeless, hence loopless. The value at $q=1$ is
zero because the trivial group has no non-zero element. A cubic
multigraph has no nowhere-zero $\mathbb Z_2$-flow, since its degrees are
odd. By Propositions~6.4.2 and~6.4.5(ii) in the book~\bothcite{Die25} of
Diestel, $G$ has a nowhere-zero $\mathbb Z_3$-flow if and only if it is
bipartite, and a nowhere-zero $\mathbb F_2^2$-flow if and only if it has a
proper $3$-edge-colouring. The two propositions are stated for integer
$k$-flows on multigraphs, and the same chapter shows that these exist
exactly when nowhere-zero flows with values in a group of order $k$ do. By Satz~B of
K\H{o}nig~\bothcite{Kon16} bipartite cubic multigraphs have proper
$3$-edge-colourings, so $G$ has none of these flows.
\end{proof}

A \emph{theta graph} consists of two distinct vertices, its
\emph{branch vertices}, and three internally disjoint paths joining
them. A \emph{barbell} consists of two disjoint cycles and a path that
joins them and is internally disjoint from both. For distinct vertices
$u,v$ of a multigraph $G$, let $\Theta_{u,v}(G)$ be the number of spanning
subgraphs of $G$ that are theta graphs with branch vertices $u$ and
$v$, and let $\Theta(G)=\sum_{\{u,v\}}\Theta_{u,v}(G)$ be the number of
all spanning theta subgraphs of $G$.

\begin{lemma}\label{lem:theta}
If $G$ is a simple non-Hamiltonian cubic graph, then $\Theta_{u,v}(G)$
is even for every pair of distinct vertices $u,v$.
\end{lemma}

\begin{proof}
Fix distinct vertices $u$ and $v$. The argument is a variant of the
lollipop method of Thomason~\bothcite{Tho78} for Hamiltonian cycles. A
\emph{lollipop} is a spanning subgraph of $G$ consisting of a cycle
through $u$ and a path of length at least $1$ that starts at $u$ and is
otherwise disjoint from the cycle. In a lollipop $u$ has degree $3$,
the last vertex of the path, its \emph{tip}, has degree $1$, and every other vertex has degree $2$.

Consider the pairs $(K,e)$ in which $K$ is a lollipop whose cycle
contains $v$ and $e$ is an edge of $G$ outside $K$ at the tip of $K$.
Each such lollipop belongs to exactly two pairs, so the number of pairs
is even. We count the pairs again according to the subgraph $J=K+e$.
Let $x$ be the end of $e$ other than the tip. Then $x\ne u$, since all
three edges at $u$ lie in $K$. So $J$ is a connected spanning subgraph
in which $u$ and $x$ have degree $3$ and all other vertices have degree
$2$. Suppressing the vertices of degree $2$ leaves a connected cubic
multigraph on $\{u,x\}$, which consists either of three parallel edges
or of an edge $ux$ and a loop at each of $u,x$. Hence $J$ is a theta
graph with branch vertices $u,x$ or a barbell. Conversely, a pair
$(K,e)$ with $K+e=J$ is given by an edge $e$ of $J$ at $x$ for which
$J-e$ is a lollipop whose cycle contains $v$, and we count these edges.

Let $J$ be a barbell. Deleting its edge at $x$ on the path between the
two cycles disconnects $J$. Deleting either of the other two edges at
$x$ leaves the cycle through $u$ and a path starting at $u$, which is a
lollipop of the required kind if and only if $v$ lies on the cycle
through $u$. So a barbell arises from no pair or from two.

Let $J$ be a theta graph. None of its three paths is a single edge,
since the other two paths would then form a Hamiltonian cycle of $G$.
Deleting any of the three edges at $x$ therefore leaves a lollipop,
whose cycle is formed by two of the three paths. If $x=v$, all three of
these cycles contain $v$. If $x\ne v$, then $v$ is an internal vertex of
one of the three paths, and exactly two of the cycles contain $v$.

Thus $J$ arises from an odd number of pairs exactly when it is a theta
graph with branch vertices $u$ and $v$. As the number of pairs is even,
$\Theta_{u,v}(G)$ is even.
\end{proof}

A matching $M$ of a cubic multigraph $G$ is \emph{admissible} if every
component of $G-M$ has an even number of vertices. For a multigraph $H$ with $c(H)$ components, let
$b_1(H)=|E(H)|-|V(H)|+c(H)$ denote its \emph{cycle rank}, the dimension
of its binary cycle space.

\begin{lemma}\label{lem:projection}
For every loopless cubic multigraph $G$,
\begin{equation}\label{eq:projection}
  F_G(8)=\sum_{M\ \mathrm{admissible}}
         2^{b_1(G-M)}F_{G-M}(4),
\end{equation}
where $M$ ranges over the admissible matchings of $G$.
\end{lemma}

\begin{proof}
Write a nowhere-zero $\mathbb F_2^3$-flow on $G$ as a pair $(g,z)$ of
an $\mathbb F_2^2$-flow $g$ and an $\mathbb F_2$-flow $z$, and let $M$
be the set of edges on which $g$ vanishes, so that $z=1$ on $M$. The
set $M$ is a matching. Indeed, if $g$ vanished on two edges at a
vertex, it would vanish on the third by conservation, and $z$ would
equal $1$ on all three, contradicting conservation for $z$.

Fix a matching $M$ and put $H=G-M$. The $\mathbb F_2^2$-flows on $G$
that vanish exactly on $M$ are the nowhere-zero $\mathbb F_2^2$-flows
on $H$, extended by zero, and there are $F_H(4)$ of them. Each of them
is completed to a nowhere-zero $\mathbb F_2^3$-flow by any
$\mathbb F_2$-flow $z$ on $G$ with $z=1$ on $M$. On $H$ such a $z$ is a
function $E(H)\to\mathbb F_2$ whose sum over the edges at a vertex is
$1$ if $M$ covers the vertex and $0$ otherwise. A function with
prescribed vertex sums exists if and only if the prescribed sums add to
zero on every component of $H$, because the edges of a spanning tree of
a component, each of which changes the sums at its two ends, generate
all vectors of even weight on the vertices of that component. When the
functions exist, they form a coset of the binary cycle space of $H$, so
there are $2^{b_1(H)}$ of them.

Let $S$ be the vertex set of a component of $H$, let $\delta_G(S)$ be
the set of edges of $G$ with exactly one end in $S$, and let $E_G(S)$
be the set of edges with both ends in $S$. An edge of $M$ with both
ends in $S$ covers two vertices of $S$, and every edge of $\delta_G(S)$
lies in $M$ and covers one. So the prescribed sums on $S$ add to
\[
  |\delta_G(S)|=3|S|-2|E_G(S)|\equiv|S|\pmod2,
\]
and they add to zero if and only if $|S|$ is even.
Hence $z$ exists if and only if $M$ is admissible, and summing over $M$
gives~\eqref{eq:projection}.
\end{proof}

\begin{lemma}\label{lem:mod16}
For every simple snark $G$,
\begin{equation}\label{eq:mod16}
  F_G(8)\equiv8\Theta(G)\equiv0\pmod{16}.
\end{equation}
\end{lemma}

\begin{proof}
We evaluate the terms of~\eqref{eq:projection} modulo $16$. Write
$|V(G)|=2h$, let $M$ be an admissible matching, and put $H=G-M$ and
$r=h-|M|$. Then $H$ has $2r$ vertices of degree $3$, and all its other
vertices have degree $2$, so $|E(H)|-|V(H)|=r$. Let $\alpha$ be the
number of components of $H$ that are cycles and $\beta$ the number
that contain a vertex of degree $3$. Then
\[
  b_1(H)=r+\alpha+\beta.
\]
A cycle has $3$ nowhere-zero $\mathbb F_2^2$-flows. On a component with
a vertex $x$ of degree $3$, the group $\mathrm{GL}(2,2)$, which has
order $6$, acts freely on the nowhere-zero $\mathbb F_2^2$-flows,
because such a flow takes all three non-zero values on the edges at
$x$. Since $F_H(4)$ is the product of these numbers of flows over the
components of $H$,
\[
  3^{\alpha}6^{\beta}\mid F_H(4),\qquad
  2^{r+\alpha+2\beta}\mid 2^{b_1(H)}F_H(4).
\]
If $r=0$, then $H$ is a $2$-factor of $G$ whose cycles are all even,
since $M$ is admissible. Colouring the edges of each cycle alternately
with two colours and the edges of $M$ with a third would give a proper
$3$-edge-colouring of the snark $G$. So $r\ge1$, and hence
$\beta\ge1$. If $r\ge2$, or if $r=1$ and $\alpha\ge1$, then
$r+\alpha+2\beta\ge4$ and the term of $M$ is divisible by $16$.

In the remaining case $r=1$ and $\alpha=0$. By the handshaking
lemma the two vertices of degree~$3$ lie in one component, which is all
of $H$ because $\alpha=0$. As in the proof of \cref{lem:theta},
$H$ is a barbell or a theta graph. A barbell has a bridge, so its term
is zero. A theta graph has $b_1(H)=2$ and $F_H(4)=6$, because its three
paths carry the three non-zero elements of $\mathbb F_2^2$ in some
order, so its term is $24\equiv8\pmod{16}$. Every spanning theta
subgraph $J$ of $G$ occurs here for exactly one admissible matching,
namely $E(G)\setminus E(J)$. This proves the first congruence
in~\eqref{eq:mod16}.

A Hamiltonian cycle of $G$ would have even length, and its complement
would be a perfect matching, so $G$ would again have a proper
$3$-edge-colouring. Thus $G$ is non-Hamiltonian, and \cref{lem:theta}
gives the second congruence.
\end{proof}

\begin{proof}[Proof of \cref{thm:240}]
Let $G$ be a simple snark. By Vizing's theorem~\bothcite{Viz64} the
simple cubic graph $G$ has chromatic index at most four, hence exactly
four, and so $120\mid F_G(0)$ by \citep[Theorem~1.2]{AK19}. By
\cref{lem:small} we can write
\[
  F_G(q)=(q-2)(q-4)C(q),\qquad C(q)\in\mathbb Z[q].
\]
Hence $F_G(0)=8C(0)$ and $F_G(8)=24C(8)$. Because
$C(8)\equiv C(0)\pmod2$, \cref{lem:mod16} gives
\[
  F_G(0)\equiv F_G(8)\equiv0\pmod{16}.
\]
As $\operatorname{lcm}(16,120)=240$, the integer $F_G(0)$ is divisible
by $240$.

Now let $G$ be a connected bridgeless cubic multigraph with no proper
$3$-edge-colouring, and suppose that parallel edges join two vertices
$u$ and $v$. There are exactly two such edges, since three would make
$G$ the multigraph $\Theta_3$, which has a proper $3$-edge-colouring.
Let $ux$ and $vy$ be the remaining edges at $u$ and $v$. Then
$x\ne y$, for otherwise the third edge at $x$ would be a bridge. Let
$H$ be the cubic multigraph obtained from $G$ by deleting $u$ and $v$
and adding a new edge $xy$. It is connected, and it is bridgeless,
because a bridge of $H$ other than $xy$ would be a bridge of $G$, and
if $xy$ were a bridge of $H$ then $ux$ would be a bridge of $G$.
Applying~\eqref{eq:digon} to $u$ and suppressing $v$ gives
\[
  F_G(q)=(q-2)F_H(q).
\]
\Needspace{3\baselineskip}
At $q=4$ this shows that $H$ has no proper $3$-edge-colouring either.
Each reduction removes two vertices, so after some number $k$ of
reductions we reach a simple snark $S$ with $F_G(q)=(q-2)^k F_S(q)$. In
particular $F_G(0)=(-2)^k F_S(0)$ is divisible by $240$.

If $G$ has a bridge, as it does when it has a loop, then $F_G=0$. If
$G$ is disconnected, then $F_G$ is the product of the flow polynomials
of its components, at least one of which has no proper
$3$-edge-colouring. This proves the divisibility in all cases.

Finally, let $G$ be the Petersen graph. Its flow polynomial is given
by Jacobsen and Salas~\bothcite{JS13} in the remarks after their
Conjecture~1.2:
\begin{equation}\label{eq:petersen}
  F_G(q)=(q-1)(q-2)(q-3)(q-4)(q^2-5q+10).
\end{equation}
Thus $F_G(0)=240$, so $240$ is best possible.
\end{proof}

\begin{proof}[Proof of \cref{cor:336}]
Let $G$ be a cubic multigraph with no proper $3$-edge-colouring. If
$G$ has a bridge, then $F_G=0$. Otherwise some component $K$ of $G$ is
a snark, and $F_K$ divides $F_G$. The preceding proof provides a simple
snark $S$ and an integer $k\ge0$ with $F_K(q)=(q-2)^k F_S(q)$. Thus
$F_K(8)=6^k F_S(8)$, and $16\mid F_K(8)$ by \cref{lem:mod16}. By
\cref{lem:small}, the integer $7\cdot6\cdot5\cdot4=840$ divides
$F_K(8)$ as well. Hence
\[
  \operatorname{lcm}(16,840)=1680\mid F_K(8),
\]
and so $1680\mid F_G(8)$.

For the second statement, the three coordinates of a nowhere-zero
$\mathbb F_2^3$-flow on $G$ are elements of the binary cycle space
whose supports cover $E(G)$. They are linearly independent, for
otherwise their span would be generated by two elements, which would
form a nowhere-zero $\mathbb F_2^2$-flow, contradicting $F_G(4)=0$, which holds by
\cref{lem:small}. Conversely, every
ordered basis of a $3$-dimensional subspace whose elements together
cover $E(G)$ is such a flow, since an edge outside the supports of the
three basis elements lies outside the support of every element of the
subspace. A $3$-dimensional space over $\mathbb F_2$ has
$(8-1)(8-2)(8-4)=168$ ordered bases. Hence the number of these
subspaces is $F_G(8)/168$, which is divisible by $10$.

For the Petersen graph, \eqref{eq:petersen} gives
$F_G(8)=840\cdot34=1680\cdot17$. For a second example take the path
$1,\ldots,18$ and add the ten edges
\[
  \begin{gathered}
    (1,5),\ (1,13),\ (2,10),\ (3,7),\ (4,9),\\
    (6,18),\ (8,16),\ (11,15),\ (12,17),\ (14,18).
  \end{gathered}
\]
For this cubic graph $B$, one of the Blanu\v{s}a snarks,
repeated use of~\eqref{eq:dc} gives the flow polynomial below.
To reproduce the calculation, return zero at a bridge, remove each loop
with a factor of $q-1$, and return one on edgeless graphs. This gives
\begin{multline*}
  F_B(q)=(q-1)(q-2)(q-3)(q-4)\\
  {}\times(q^6-17q^5+128q^4-549q^3+1423q^2-2126q+1440),
\end{multline*}
so $F_B(4)=0$ and $B$ has no proper $3$-edge-colouring. Moreover
$F_B(8)=1680\cdot11896$. Since $17$ does not divide
$11896$, the greatest common divisor of the two values is $1680$, which
is therefore best possible.
\end{proof}

\Needspace{5\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}
\raggedright

\endgroup
\end{document}